\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=2cm,bottom=2cm]{geometry}
\usepackage{xcolor,microtype,mathtools,amssymb,amsthm}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,
  citecolor=blue,urlcolor=blue,
  bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=2,
  pdfpagemode=UseOutlines,
  unicode=true,
 backref=page
 ]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifnum#1>0\relax\space\textup{\bfseries\small\fbox{cite: #2}}\fi}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{remark}[theorem]{Remark}

\usepackage{needspace}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\D}{\mathcal D}
\newcommand{\V}{\mathcal V}
\newcommand{\HH}{\mathcal H}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\newcommand{\cx}{\coloneqq}
\hypersetup{pdftitle={Fourier multipliers at the quadratic variation endpoint},
 pdfauthor={Sheng-Chen Mao and Ye Zhang},
 pdfsubject={Harmonic analysis},pdfkeywords={Fourier multiplier, bounded variation, Hardy space, Orlicz space}}
\title{\Large\bfseries Fourier multipliers at the quadratic variation endpoint}
\author{Sheng-Chen Mao \and Ye Zhang}
\date{}

\begin{document}
\maketitle

\noindent\textbf{Abstract.}
Tao and Wright  \cite{TW01} asked whether Fourier multipliers of uniformly bounded quadratic variation on dyadic bands map $H^1$ and, locally, $L(\log L)^{1/2}$ into weak $L^1$. We construct a single smooth symbol for which both estimates fail locally, even though its rescaled dyadic pieces are uniformly $1/2$-H\"older continuous. For this H\"older class we prove a global distributional estimate with Orlicz growth $t\sqrt{\log t}\log\log t$ and show that this growth is necessary even locally. The sharp uniform weak $(p,p)$ bound has order $(p-1)^{-1/2}\log(1/(p-1))$ as $p\downarrow1$. For the full class we obtain a global distributional estimate with growth $t\log t\log\log\log t$ and an $O((p-1)^{-1})$ weak $(p,p)$ bound. The proofs use smooth interpolation of symbols and a discrete convolution construction based on Rudin--Shapiro polynomials.



\section{Introduction}

For Fourier multipliers of uniformly bounded $r$-variation on dyadic bands, $1\le r<2$, Tao and Wright \cite[Theorem~1.4 and Corollary~8.1]{TW01} proved weak $L^1$ estimates on $H^1$ and locally on $L(\log L)^{1/2}$. In \cite[p.~546]{TW01} they asked whether these estimates persist at $r=2$ and suggested studying symbols whose localized dilates are uniformly $1/2$-H\"older continuous. We show that both estimates fail even in this case. For the local Orlicz estimate the exact additional factor is $\log\log t$.

To state our results, let $\D=\{\pm[2^j,2^{j+1}):j\in\Z\}$. For an interval $I$ and $1\le r<\infty$ we use
\[
 v_r(g;I)=\sup_{\xi_0<\cdots<\xi_n,\ \xi_i\in I}
 \left(\sum_{i=1}^{n}|g(\xi_i)-g(\xi_{i-1})|^r\right)^{1/r},\quad
 \|m\|_{\V_r}=\|m\|_\infty+\inf_{g=m\ \mathrm{a.e.}}\sup_{I\in\D}v_r(g;I),
\]
where the infimum is over bounded representatives. The multiplier $T_m$ is defined on $L^2(\R)$ by $\widehat{T_m f}=m\widehat f$, with $\widehat f(\xi)=\int_\R f(x)e(-x\xi)\dd x$ and $e(t)=\exp(2\pi i t)$. By the theorem of Coifman, Rubio de Francia, and Semmes \cite{CRS88}, every $m\in\V_2$ is an $L^p$ multiplier for $1<p<\infty$.

We write $A\lesssim B$ if $A\le CB$ for a uniform constant $C$, and $A\sim B$ if $A\lesssim B$ and $B\lesssim A$. Subscripts on inequality signs indicate dependence of the constant on the indicated parameters. For the H\"older class, we introduce
\begin{equation}\label{bhphi}
 B(m)=\sup_{j\in\Z,\,\pm}\|m(\pm 2^j\cdot)\|_{C^{1/2}((1,2))},\qquad
 \Phi(t)=\int_0^t\sqrt{\log(\e+s)}\,\log\log(\e^\e+s)\dd s .
\end{equation}
In the definition of $B(m)$ in \eqref{bhphi} we take continuous representatives on the open bands and allow jumps between bands. By taking one-sided traces and summing squared increments on each band, we obtain $\|m\|_{\V_2}\le 2B(m)$. We have $\Phi(t)\sim t\sqrt{\log t}\log\log t$ as $t\to\infty$.

We write $d_g(\lambda)=|\{x:|g(x)|>\lambda\}|$ and $\|g\|_{p,\infty}=\sup_{\lambda>0}\lambda d_g(\lambda)^{1/p}$. For a measurable set $E$ the local weak norm is $\|g\|_{L^{p,\infty}(E)}=\|g\ind_E\|_{p,\infty}$. Put $N_p(m)=\|T_m\|_{L^p\to L^{p,\infty}}$ and $P=(p-1)^{-1}$. On $H^1(\R)$ we use the norm $\|f\|_{H^1}=\|f\|_1+\|\HH f\|_1$, where $\HH$ denotes the Hilbert transform (see Stein \cite[Chapters~III and IV]{Ste93}). For the local estimates we use $Q=[-1,2]$ and $Q_0=[0,1]$. For a finite Young function $\Psi$ (convex, nondecreasing, vanishing at zero and tending to infinity), we use the Luxemburg norm $\|f\|_{L^\Psi(Q)}=\inf\{a>0:\int_Q\Psi(|f|/a)\le1\}$.

\begin{theorem}\label{hold}
If $B(m)\le1$, then for $f\in L^1\cap L^2$ and $\lambda>0$,
\begin{equation}\label{mod}
 d_{T_m f}(\lambda)\lesssim\int_\R\Phi(|f|/\lambda).
\end{equation}
The local bound
\begin{equation}\label{loc}
 \|T_m f\|_{L^{1,\infty}(Q_0)}\lesssim_\Psi\|f\|_{L^\Psi(Q)},\qquad \supp f\subset Q,
\end{equation}
holds uniformly for $B(m)\le1$ if and only if $\Psi(t)\gtrsim\Phi(t)$ for all sufficiently large $t$.

There is a single $M\in C^\infty(\R)$ supported in $[1,\infty)$ with $B(M)\le1$ for which \eqref{loc} on $C_c^\infty(Q^\circ)$ already forces this growth. For every $\eta\in C_c^\infty(\R\setminus\{0\})$ we have $\sup_j\|\eta M(2^j\cdot)\|_{C^{1/2}(\R)}<\infty$. The same symbol satisfies
\begin{equation}\label{h1}
 \sup_{\substack{0\ne f\in C_c^\infty(Q^\circ)\\ \int f=0}}
 \frac{\|T_Mf\|_{L^{1,\infty}(Q_0)}}{\|f\|_{H^1(\R)}}=\infty
\end{equation}
and, as $p\downarrow1$,
\begin{equation}\label{popt}
 N_p(M)\sim\sup_{B(m)\le1}N_p(m)\sim\sqrt P\log(\e+P).
\end{equation}
\end{theorem}

To formulate our estimate for the full class $\V_2$, we introduce the larger Orlicz function
\begin{equation}\label{pside}
 \Psi_*(t)=\int_0^t\log(\e+s)\log\log\log(\e^{\e^\e}+s)\dd s
 \sim t\log t\log\log\log t\quad(t\to\infty).
\end{equation}

\begin{theorem}\label{v2}
Suppose $\|m\|_{\V_2}\le1$. If $L\ge1$, $\lambda>0$, and $f\in L^1$ satisfies $\|f\|_\infty\le 2^L\lambda$, then
\begin{equation}\label{shgt}
 d_{T_m f}(\lambda)\lesssim L\|f\|_1/\lambda .
\end{equation}
Consequently $N_p(m)\lesssim P$ for $1<p\le2$. The distributional estimate \eqref{mod} holds with $\Psi_*$ in \eqref{pside} in place of $\Phi$.
\end{theorem}

We comment that, for the full class $\V_2$ the necessary Orlicz growth in Theorem~\ref{hold} and the sufficient growth in Theorem~\ref{v2} do not coincide. It remains open whether both sharp H\"older bounds extend to $\V_2$.

To compare the bound for $d_{T_m f}(\lambda)$ in \eqref{shgt} with the known $R_{2,1}$ estimate, recall that an $R_2$ atom is a sum $\sum_I c_I\ind_I$ over disjoint intervals with $\sum_I|c_I|^2\le1$. The $R_2$ norm is the infimum of the $\ell^1$ norms of the coefficients in atomic decompositions, and the $R_{2,1}$ norm is the supremum of these norms over dyadic bands. By Krause \cite[Lemma~4.1]{Kra14}, on each band a symbol in the unit ball of $\V_r$ admits step approximations with $O(2^k)$ steps and uniform error $O(2^{-k/r})$. Successive differences are $O(2^{k(1/2-1/r)})$ multiples of atoms. At $r=2$, truncation at $k=\lceil L\rceil$ yields an $R_{2,1}$ norm of $O(L)$. By Plancherel's theorem, the error contributes $O(\|f\|_1/\lambda)$ to the distribution function at $\lambda/2$. By the global estimate of \cite[Theorem~B, $\tau=1$]{BCPV25}, applied to the approximant divided by $CL$, one obtains an upper bound of $O(L^{3/2}\|f\|_1/\lambda)$, since $L\sqrt{\log(\e+L2^L)}\lesssim L^{3/2}$. The linear dependence on $L$ in \eqref{shgt} improves this truncation argument.

Kr\'ol \cite[Theorems~1.2 and 1.6]{Kro26} proved strong-type estimates for more general partitions and power weights. In his second example on p.~28 the output for a fixed Schwartz function $f$ is $G(x)=\sum_{n\ge1}b_n f(x-L_0n)$, where $|b_n|\sim n^{-\beta}$, $\beta=1/2+1/r$, and $L_0$ is a sufficiently large constant. By rapid decay, $|G(x)|\lesssim_{L_0}(1+|x|)^{-\beta}$, whereas the bound preceding (21) in \cite{Kro26} yields the reverse inequality near each $L_0n$. Thus the decreasing rearrangement satisfies $G^*(t)\sim t^{-\beta}$ at infinity. For $r>2$ and $1/p=\beta$ this rules out boundedness from $L^p$ to $L^{p,q}$ for every finite $q$, in particular $q=p/(p-1)$ (see Tao and Wright \cite[p.~546]{TW01}). At $r=2$, however, this particular output belongs to weak $L^1$.

This article is organized as follows. In Section~\ref{up}, we estimate the interpolation error in Lemma~\ref{remL} by grouping frequency windows according to their relative width or the variation of the symbol. In Section~\ref{disc} we use complementary Rudin--Shapiro polynomials to make contributions from several spatial grids add with the same sign. We obtain the factor $\log\log t$ on one band and gain $\sqrt{\log t}$ by combining many bands. In Section~\ref{lower} we combine these estimates to prove the sharp bounds, and the construction on one band also answers a question of Krause (see Remark~\ref{kra}).

\section{Upper bounds}\label{up}

On an interval of length $s$ we approximate each symbol at frequencies $2^j>16/s$ by a smooth interpolant of mesh $2^{-N}/s$. The corresponding estimate in $L^1$ outside a dilate of the interval has at most linear growth in $N$. H\"older continuity accounts for a factor $2^{-N/2}$ in the $L^2$ estimate for the error. For general quadratic variation we use $N=0$ and sort windows of length $2/s$ by variation.

We decompose $m=\sum_j a_j$, where $a_j$ agrees with $m$ on $2^j\le|\xi|<2^{j+1}$ and vanishes elsewhere. Under the hypotheses of Theorem~\ref{v2}, a representative may be chosen with dyadic variations at most two and values in the closed disk of radius $\|m\|_\infty$ (by orthogonal projection onto that disk). The additional jumps at band endpoints cost a bounded amount, so
\begin{equation}\label{var}
 \|a_j\|_\infty+v_2(a_j;\R)\lesssim 1 .
\end{equation}
Under the hypotheses of Theorem~\ref{hold}, we first subtract on each signed band the affine interpolant of the two one-sided traces. These interpolants form a bounded symbol of uniformly bounded first variation on dyadic bands. By the Marcinkiewicz multiplier estimate in \cite[Theorem~A, $\tau=1$]{BCPV25}, the multiplier defined by their sum satisfies the distributional estimate \eqref{mod} with $t\sqrt{\log(\e+t)}$ in place of $\Phi(t)$. Since $\Phi(2t)\lesssim\Phi(t)$, it suffices to treat the remainders. We continue to denote by $a_j$ the remainders, extended by zero to the endpoints and the complement of the bands. In addition to the variation bound \eqref{var}, their zero traces imply
\begin{equation}\label{hreg}
 |a_j(\xi)-a_j(\zeta)|\lesssim 2^{-j/2}|\xi-\zeta|^{1/2}\qquad(\xi,\zeta\in\R).
\end{equation}

\subsection{Fourier samples and smooth interpolation}

We first control the square sum of local Fourier suprema, which will enter both estimates for the interpolated symbol and its error. For an interval $I$ of length $s$ and center $c_I$, a function $b$ supported on $I$ and $a=0,1,\ldots$, we write $b^{[a]}(x)=((x-c_I)/s)^a b(x)$. On the enlarged bands $\mathcal B_j=\{\xi:2^{j-4}\le|\xi|\le 2^{j+5}\}$ put
\begin{equation}\label{e1}
 B_{I,j}(b)=\max_{0\le a\le2}\sup_{\xi\in\mathcal B_j}|\widehat{b^{[a]}}(\xi)|,\qquad
 B_I(b)=\Big(\sum_{2^js>16}B_{I,j}(b)^2\Big)^{1/2}.
\end{equation}
We also set $Z_I(0)=0$, and for $t=\|b\|_1>0$ we define
\begin{equation}\label{ZI} Z_I(b)=t\sqrt{\log(\e+s\|b\|_\infty/t)}.\end{equation}

\begin{lemma}\label{zygL}
Every bounded $b$ supported on $I$ satisfies
\begin{equation}\label{zyg}
 B_I(b)\lesssim Z_I(b),\qquad
 \Big(\sum_{2^js>16}\sup_{\xi\in\mathcal B_j}|\widehat{b^{[a]}}(\xi)|^2\Big)^{1/2}
 \lesssim 2^{-a}Z_I(b)\quad(a\ge0).
\end{equation}
\end{lemma}
\begin{proof}
After rescaling, we work with $q(x)=s b(c_I+sx)$ supported on $[-1/2,1/2]$ and arbitrary $\lambda_j\in s\mathcal B_j$ for $2^js>16$. We have $|\lambda_j|>1$. Within each residue class of $j$ modulo $11$, successive absolute values have ratio at least four. Thus any nonempty signed sum of distinct frequencies in one class has modulus $>1/2$.

For a finite sum $D(x)=\sum z_j e(\lambda_jx)$ in one class with $\sum|z_j|^2=1$ we have
\[
 \int_{-1/2}^{1/2}\exp(u\operatorname{Re}D)\dd x\lesssim\exp(Cu^2)\qquad(u\in\R).
\]
Indeed the terms with $|uz_j|>1/2$ cost at most $2u^2$ in the exponent. For the remaining terms, we apply $\exp(v)\le(1+v)\exp(Cv^2)$ for $|v|\le1/2$. We integrate the nonnegative product of the linear factors against $\rho=C|(\ind_{[-1/4,1/4]})^\vee|^2$ with $C$ chosen so that $\rho\ge1$ on $[-1/2,1/2]$. The Fourier transform $\widehat\rho$ is supported in $[-1/2,1/2]$ by convolution, so only the constant term of the product contributes. Applying the exponential estimate to $\pm D,\pm iD$ and optimizing in $u$, we obtain a tail bound $C\exp(-cv^2)$ for $|D|>v$ on the unit interval. Hence
\[
 \int |x^a qD|\dd x\lesssim 2^{-a}\int_0^\infty\min(t,C\|q\|_\infty e^{-cv^2})\dd v
 \lesssim 2^{-a}Z_I(b).
\]
Both bounds for the Fourier suprema in \eqref{zyg} now follow by duality and the independent choices of $\lambda_j$.
\end{proof}

We choose a nonnegative $\varphi\in C_c^\infty((-1,1))$ with $\sum_{n\in\Z}\varphi(\cdot-n)=1$. For $2^js>16$ and $R\ge s$, the interpolated symbol is
\begin{equation}\label{ajR} A_{j,R}(\xi)=\sum_n a_j(n/R)\varphi(R\xi-n).\end{equation} This symbol is supported in $\mathcal B_j$. On $J_n=[n/R,(n+1)/R]$ only the two endpoint values enter with weights summing to one. Thus $|A_{j,R}'|\lesssim Rv_2(a_j;J_n)$ and $|a_j-A_{j,R}|\le v_2(a_j;J_n)$ there. By concatenating partitions and using the variation bound \eqref{var}, we obtain
\begin{equation}\label{intr}
 R^{-1}\|A'_{j,R}\|_2^2+R\|a_j-A_{j,R}\|_2^2
 \lesssim\sum_n v_2(a_j;J_n)^2\lesssim1 .
\end{equation}
Under \eqref{hreg} we also have $\|a_j-A_{j,R}\|_\infty\lesssim(2^jR)^{-1/2}$.

For bounded $b$ supported on $I$ and every integer $N\ge0$ we claim
\begin{equation}\label{smth}
 \Big\|\sum_{2^js>16} T_{A_{j,2^Ns}}b\Big\|_{L^1((12I)^c)}
 \lesssim (1+N)Z_I(b).
\end{equation}
For this purpose, consider a finite family of smooth symbols $C_j$ supported in $\mathcal B_j$ with $\|C'_j\|_2\lesssim\sqrt R$. For $|x-c_I|>6R$, the identity $(C'_j)^\vee(x)=-2\pi i x\check C_j(x)$ and the geometric expansion of $1/(x-y)$ about $y=c_I$ give
\[
 \sum_{2^js>16}T_{C_j}b(x)=
 -\frac1{2\pi i s}\sum_{a\ge0}\left(\frac{s}{x-c_I}\right)^{a+1}
 \sum_{2^js>16}T_{C'_j}b^{[a]}(x).
\]
By Lemma~\ref{zygL}, in particular \eqref{zyg}, the inner sum has $L^2$ norm $O(\sqrt R\,2^{-a}Z_I(b))$ by Plancherel and bounded overlap. The factor $(s/(x-c_I))^{a+1}$ has $L^2$ norm $O(sR^{-1/2}6^{-a})$ on this region. Cauchy--Schwarz gives an $L^1$ bound $CZ_I(b)$. If $\|C_j\|_2\lesssim R^{-1/2}$, Plancherel and \eqref{zyg} bound the $L^2$ norm of the left side by $CR^{-1/2}Z_I(b)$, giving the same $L^1$ bound on $|x-c_I|\le6R$. By \eqref{intr} we may apply the exterior estimate to $A_{j,s}$ and the whole-line estimate to each difference $A_{j,R}-A_{j,R/2}$ with $R=2^ns$, $1\le n\le N$. Telescoping and passage to the limit by Plancherel and Fatou's lemma prove \eqref{smth}.

\subsection{The interpolation error}

The estimate for $a_j-A_{j,2^Ns}$, with $A_{j,R}$ as in \eqref{ajR}, depends on how the variation is distributed within each band. Let $I$ range over finitely many disjoint dyadic intervals, each of length $s=|I|$ depending on $I$, and let $u_I\in L^2$ be supported on $I$. We take $N=0$ under \eqref{var} alone and allow any integer $N\ge0$ under \eqref{hreg}.

\begin{lemma}\label{remL}
For every integer $K\ge1$ we have
\begin{equation}\label{rem}
 \Big\|\sum_I\sum_{2^js>16}T_{a_j-A_{j,2^Ns}}u_I\Big\|_2
 \lesssim 2^{-N/2}\left[
 \sqrt{K}\left(\sum_I\frac{B_I(u_I)^2}{s}\right)^{1/2}
 +2^{-K/2}\left(\sum_I\|u_I\|_2^2\right)^{1/2}\right].
\end{equation}
\end{lemma}

\begin{proof}
It suffices by Plancherel to consider finitely many bands. For $2^js>16$ we use the windows $W=[(n-1)/s,(n+1)/s]$ meeting the support of $a_j$ or $A_{j,2^Ns}$. They lie in $\mathcal B_j$ since $2^j-3/s\le|\xi|\le 2^{j+1}+3/s$ there. We set $\varphi_W(\xi)=\varphi(s\xi-n)$ and let $B_{I,W}$ denote the quantity $B_{I,j}(u_I)$ in \eqref{e1} with $\mathcal B_j$ replaced by $W$. We sum over pairs $(j,W)$, counting each window once per band. We have
\begin{equation}\label{win}
 |T_{\varphi_W}u_I(y)|\lesssim s^{-1}B_{I,W}(1+|y-c_I|/s)^{-2},\qquad
 \sum_{j,W} B_{I,W}^2\lesssim s\|u_I\|_2^2 .
\end{equation}
Indeed, for $v_a(\xi)=e(c_I\xi)\widehat{u_I^{[a]}}(\xi)$ we have $v_a'=-2\pi i s v_{a+1}$. Two integrations by parts applied to $\varphi_W v_0$ give the decay. Applying $\sup_W|v_a|^2\lesssim s\int_W|v_a|^2+s^{-1}\int_W|v_a'|^2$ for $0\le a\le2$ and using Plancherel and bounded overlap give the square sum.

We decompose $a_j-A_{j,2^Ns}=\sum_W\varphi_W r_{j,s,W}$. We choose the factors and indices $k=k(j,W)\ge0$ below so that $\sum_W2^{-k(j,W)}\lesssim1$ for each $I,j$. For $g\in L^2$ and $x\in I$ we seek bounds
\begin{equation}\label{du}
 \begin{aligned}
 |\langle T_{\varphi_W r_{j,s,W}}u_I,g\rangle|
 &\lesssim 2^{-(N+k)/2}B_{I,W} U_{j,k,W}g(x),\\
 \sum_{(j,W):\,k(j,W)=k}|U_{j,k,W}g(x)|^2
 &\lesssim |S_k g(x)|^2,\qquad \|S_kg\|_2\lesssim\|g\|_2 ,
 \end{aligned}
\end{equation}
where the sum is for fixed $I$ but $S_k$ is independent of $I$. For a bounded symbol $r$, the decay in \eqref{win}, integrated on successive dilates of $I$, bounds $|\langle T_{\varphi_W}u_I,T_{\bar r}g\rangle|$ by $CB_{I,W}\mathcal M(T_{\bar r}g)(x)$, where $\mathcal M$ is the uncentered Hardy--Littlewood maximal operator. Only the values of $r$ on $W$ matter in this pairing.

\emph{H\"older continuity.} We use $k=j+\log_2 s$ and $r_{j,s,W}=a_j-A_{j,2^Ns}$. There are $O(2^k)$ windows and \eqref{hreg} implies $\|r_{j,s,W}\|_\infty\lesssim 2^{-(N+k)/2}$. We set
\[
 U_{j,k,W}g=\mathcal M(T_{2^{(N+k)/2}\overline{r_{j,s,W}}\ind_W}g).
\]
Since $j,k$ determine $s=2^{k-j}$, we take $S_k g$ to be the pointwise $\ell^2$ norm over all such $(j,W)$. Its $L^2$ bound in \eqref{du} follows from the maximal theorem in \cite[Chapter~2]{Gra14}, Plancherel and bounded overlap.

\emph{Quadratic variation.} Here $N=0$. We define $V_j(\xi)=v_2(a_j;(-\infty,\xi])^2$. By \eqref{var} we may assume $V_j\le1$ after a fixed rescaling. Concatenating partitions gives $|a_j(v)-a_j(u)|^2\le V_j(v)-V_j(u)$ for $u<v$. We use $r_{j,s,W}=a_j-a_j(n/s)$ and assign the weight $w_W=V_j(\sup W)-V_j(\inf W)$ on each band. Windows of zero weight do not contribute, since $r_{j,s,W}$ vanishes on $W$. Every remaining window is assigned the index $k$ so that $2^{-k-1}<w_W\le 2^{-k}$. Separating even and odd $n$ gives $\sum_Ww_W\le2$ and hence $\sum_W2^{-k(j,W)}\le4$.

For each pair $j,k$ we partition $\mathcal B_j$ into intervals $\Delta$ according to the sign of $\xi$ and the value of $\lfloor 2^kV_j(\xi)\rfloor$. We disregard intersections of measure zero. Each class $k$ window meets at most three such intervals. Conversely, for fixed $s$ each $\Delta$ meets boundedly many class $k$ windows. Indeed, within each parity their intervals $[V_j(\inf W),V_j(\sup W)]$ have disjoint interiors, lengths in $(2^{-k-1},2^{-k}]$, and meet the same interval of length $2^{-k}$. For some $\xi_\Delta\in\Delta$ we set $r_\Delta=2^{k/2}(a_j-a_j(\xi_\Delta))\ind_\Delta$. Then $\|r_\Delta\|_\infty\le1$ and on $W\cap\Delta$,
\[
 2^{k/2}r_{j,s,W}=r_\Delta+c_{W,\Delta},\qquad
 c_{W,\Delta}=2^{k/2}(a_j(\xi_\Delta)-a_j(n/s)).
\]
Comparing both values with $a_j$ at a point in $W\cap\Delta$, we obtain $|c_{W,\Delta}|\le2$. We take $U_{j,k,W}g$ to be the sum of $\mathcal M(T_{\overline{r_\Delta}}g)+\mathcal M(T_{\ind_\Delta}g)$ over $\Delta$ meeting $W$, and $S_kg$ the pointwise $\ell^2$ norm of these expressions over $(j,\Delta)$. The two counting bounds and the same $L^2$ argument prove \eqref{du}.

For $k\le K$ we apply Cauchy--Schwarz in \eqref{du} over all pairs at once. The bound $\sum_{j,W}2^{-k(j,W)}B_{I,W}^2\lesssim B_I(u_I)^2$ shows that this contribution is at most $C2^{-N/2}B_I(u_I)S(x)$, where $S=(\sum_{k\le K}|S_kg|^2)^{1/2}$. For each $k>K$, the bound on $\sum_{j,W} B_{I,W}^2$ in \eqref{win} yields $C2^{-(N+k)/2}s^{1/2}\|u_I\|_2S_kg(x)$. We average these bounds over $I$ and use the disjointness of the intervals. In particular,
\[
 \sum_I\frac{B_I(u_I)}{s}\int_I S
 \le\left(\sum_I\frac{B_I(u_I)^2}{s}\right)^{1/2}\|S\|_2,\qquad
 \|S\|_2\lesssim\sqrt K\|g\|_2 .
\]
Using the same inequality with $s^{1/2}\|u_I\|_2$ and $S_kg$ in place of $B_I(u_I)$ and $S$, then summing $2^{-k/2}$ over $k>K$, proves \eqref{rem} by duality.
\end{proof}

\subsection{Distribution functions and weak type norms}

We apply the bounds \eqref{smth} and \eqref{rem} for the smooth part and the interpolation error, choosing the parameters according to the size of $f$. By homogeneity we may work at threshold one. For an integrable $F\ge|f|$ with $A=\int_\R F$, we consider the maximal dyadic intervals $I$ on which the average of $F$ exceeds one. They are disjoint, $\int_I F\le2s$ and $\sum_I s\le A$. We obtain $g_0$ by replacing $f$ on each $I$ by its average and write $b_I=(f-g_0)\ind_I$. By dyadic differentiation, $\|g_0\|_2^2\le2A$. Also $\int b_I=0$, $\|b_I\|_1\le4s$ and $\sum_I\|b_I\|_1\le2A$. By Plancherel and Chebyshev's inequality, it suffices to decompose the contribution of the $b_I$ outside $\bigcup_I12I$ into terms of $L^1$ norm $O(A)$ or $L^2$ norm $O(\sqrt A)$.

Cancellation controls the low frequencies through
\begin{equation}\label{low}
 \Big\|\sum_j T_{a_j}\sum_{I:2^js\le16} b_I\Big\|_2\lesssim\sqrt A .
\end{equation}
Let $\Pi_j$ be a Fourier multiplier whose symbol is one on the band of $a_j$ and is a dyadic dilate of a smooth compactly supported function. Then $T_{a_j}=T_{a_j}\Pi_j$. For $d=j+\log_2 s\le4$ the mean value theorem gives
\[
 |\Pi_j b_I(x)|\lesssim 2^d\|b_I\|_1\,2^j(1+2^j|x-c_I|)^{-3}.
\]
At fixed $j,d$ the sum over $|I|=2^{d-j}$ has $L^\infty$ norm $O(2^d)$ by the spacing $2^d$ of the rescaled centers and $\|b_I\|_1\le4s$. Its $L^1$ norm is at most $C2^d\sum_{|I|=2^{d-j}}\|b_I\|_1$. By Plancherel and disjointness of the bands, we obtain an $L^2$ bound $C2^d\sqrt A$ at fixed $d$. Summing in $d$ proves \eqref{low}.

We first work with finite families of bands and intervals. The sum of the $b_I$ converges in $L^2$ by disjointness, as do the height truncations with their interval averages subtracted. We exhaust the bands by Plancherel and pass to distributions by Fatou's lemma along almost everywhere convergent subsequences.

\emph{The H\"older estimate.} To derive \eqref{mod}, we take $F=\Phi(|f|)$ with $\Phi$ as in \eqref{bhphi}. We set $E_0=\{|f|\le1\}$, $E_\ell=\{2^{\ell-1}<|f|\le2^\ell\}$ for $\ell\ge1$, and
\[
 t_{I,\ell}=\int_{I\cap E_\ell}|f|,\quad
 u_{I,\ell}=f\ind_{I\cap E_\ell}-s^{-1}\ind_I\int_{I\cap E_\ell}f,\quad Z_{I,\ell}=Z_I(u_{I,\ell}).
\]
Thus $b_I=\sum_\ell u_{I,\ell}$. Using $\|u_{I,\ell}\|_1\le2t_{I,\ell}$, $\|u_{I,\ell}\|_\infty\le2^{\ell+1}$ and the monotonicity in $t$ of the expression for $Z_I$ in \eqref{ZI} for a fixed supremum bound, we obtain
\[
 Z_{I,\ell}\lesssim t_{I,\ell}\sqrt{1+\ell+\log^+(s/t_{I,\ell})}
 \lesssim \sqrt{1+\ell}\,t_{I,\ell}+2^{-\ell}s,\qquad
 \sum_\ell\log(2+\ell)Z_{I,\ell}\lesssim s .
\]
Here zero masses are omitted. The second estimate follows by splitting at $t_{I,\ell}=2^{-2\ell}s$ and using $v\sqrt{\log(1/v)}\lesssim\sqrt v$ on $(0,1]$. The sum follows from $\int_I F\le2s$.

For the functions $u_{I,\ell}$ we take $N=\lceil 6\log_2(2+\ell)\rceil$ and $K=1+\ell$. The $L^1$ bounds in \eqref{smth} sum to $O(A)$. By \eqref{zyg} and orthogonal projection off the constants on each $I$,
\[
 \sum_I B_I(u_{I,\ell})^2/s\lesssim\sum_I s\le A,\qquad
 \sum_I\|u_{I,\ell}\|_2^2\le2^\ell\sum_I t_{I,\ell}\le2^\ell A .
\]
Inserting these bounds in \eqref{rem} yields an $L^2$ bound $C2^{-N/2}\sqrt{1+\ell}\sqrt A$, summable in $\ell$. Together with \eqref{low} this proves \eqref{mod}.

If $f$ is supported in $Q$, let $a>\|f\|_{L^\Phi(Q)}$. When $\lambda\ge a$, convexity bounds the right side of \eqref{mod} by $a/\lambda$. For $\lambda<a$ the measure bound follows from $|Q_0|=1$. By doubling of $\Phi$, truncation and convergence in measure on $Q_0$ extend the estimate to $L^\Phi(Q)$. The sufficient condition in \eqref{loc} follows from the continuous inclusion $L^\Psi(Q)\subset L^\Phi(Q)$ for $\Psi\gtrsim\Phi$ at infinity.

\emph{General quadratic variation.} To prove \eqref{shgt}, we set $F=L|f|$, $N=0$ and $K=\lceil L\rceil$. Now $\|b_I\|_1\le4s/L$ and $\|b_I\|_\infty\le2^{L+1}$. Thus $B_I(b_I)\lesssim Z_I(b_I)\lesssim s/\sqrt L$ by \eqref{zyg}, and $\sum_I\|b_I\|_2^2\le 2^L\|f\|_1$. The sum of the $L^1$ bounds in \eqref{smth} is $O(A)$, while the remainder in \eqref{rem} has $L^2$ norm $C(\sqrt{KA/L}+2^{(L-K)/2}\|f\|_1^{1/2})\lesssim\sqrt A$. This proves \eqref{shgt}.

For $f\in L^1\cap L^2$, Plancherel bounds the distribution function of $T_m(f\ind_{\{|f|\le2\}})$ at $1/4$ by $C\|f\|_1$. For the remaining values of $|f|$, we group the summands according to the size of $\log |f|$ and set
\[
 f_h=f\ind_{\{2^{2^h}<|f|\le 2^{2^{h+1}}\}},\quad
 G_h=|T_m f_h|,\quad \delta_h=c(h+2)^{-2}\quad(h\ge0),
\]
with $\sum_h\delta_h\le1/4$. For $\delta_h\le u\le1$ we have $\|f_h\|_\infty/u\le2^{C2^h}$, and thus $d_{G_h}(u)\lesssim2^h\|f_h\|_1/u$ by \eqref{shgt}. Integrating from $\delta_h$ to one and including $\delta_h d_{G_h}(\delta_h)$, we deduce
\[
 \sum_h\left(d_{G_h}(1)+\int_{\{\delta_h<G_h\le1\}}G_h\right)
 \lesssim\sum_h2^h\log(h+2)\|f_h\|_1\lesssim\int_\R\Psi_*(|f|).
\]
The factor $\log(1/\delta_h)\sim\log(h+2)$ accounts for the triple logarithm in $\Psi_*$ in \eqref{pside}. Outside the sets where $G_h>1$, the terms with $G_h\le\delta_h$ sum to at most $1/4$. Chebyshev's inequality for the remaining sum yields the required distributional estimate.

\emph{Weak $(p,p)$ estimates.} For $f\in L^1$ with $\|f\|_\infty\le2^L$ and $L\ge1$, both classes satisfy $d_{T_m f}(1)\lesssim W(L)\|f\|_1$, with $W(L)=\sqrt L\log(\e+L)$ by \eqref{mod} and $W(L)=L$ by \eqref{shgt}. Let $1<p\le2$ and $f\in L^p\cap L^2$. The distribution function of $T_m(f\ind_{\{|f|\le1\}})$ at $1/2$ is bounded by $C\|f\|_p^p$ by Plancherel. We write $v_h=f\ind_{\{2^{hP}<|f|\le2^{(h+1)P}\}}$ and $\gamma_h=c2^{-h/2}$ with $\sum_{h\ge0}\gamma_h\le1/2$. Since $\|v_h\|_1\le2^{-h}\|v_h\|_p^p$ and $\|v_h\|_\infty/\gamma_h\le2^{C(h+1)P}$, we obtain by applying the bound to $v_h/\gamma_h$
\[
 d_{T_m v_h}(\gamma_h)\lesssim 2^{h/2} W(C(h+1)P)\|v_h\|_1
 \lesssim (h+1)2^{-h/2} W(P)\|v_h\|_p^p.
\]
After summation, we have $d_{T_m f}(1)\lesssim W(P)\|f\|_p^p$. By scaling and density we obtain $N_p(m)\lesssim W(P)^{1/p}\lesssim W(P)$, proving Theorem~\ref{v2} and the upper bound in \eqref{popt}.

\section{A single symbol for the lower bounds}\label{lower}

The lower bounds in Theorem~\ref{hold} rely on two uses of signs. Rudin--Shapiro signs make the short translates of several grids contribute with the same sign at each integer. The resulting factor $\log J$ on one band proves the Hardy space assertion \eqref{h1}. Independent signs across $J+1$ bands yield the additional factor $\sqrt J$ needed for the sharpness of \eqref{loc} and \eqref{popt}.

\subsection{A discrete convolution estimate}\label{disc}

We begin with a discrete convolution kernel whose Fourier series is $1/2$-H\"older continuous. For $n=\sum_{\nu\ge0} b_\nu 2^\nu$ with binary digits $b_\nu$, put $h(n)=(-1)^{\sum_{\nu\ge0}b_\nu b_{\nu+1}}$. Accounting for the adjacent pair of digits crossing the boundary at $s=2^j$, $j\ge1$, we obtain
\begin{equation}\label{bit}
 h(bs+z)=h(b)h(z)(-1)^{b\ind_{\{z\ge s/2\}}},\qquad b\ge0,\quad 0\le z<s .
\end{equation}
Following Rudin \cite{Rud59}, we consider the recursion
\begin{equation}\label{rsrec}
 \mathsf P_0=\mathsf Q_0=1,\quad \mathsf P_{k+1}=\mathsf P_k+z^{2^k}\mathsf Q_k,\quad
 \mathsf Q_{k+1}=\mathsf P_k-z^{2^k}\mathsf Q_k .
\end{equation}
By induction the coefficients of $z^u$, $0\le u<2^k$, are $h(u)$ and $h(2^k+u)$, respectively. Inspired by Kr\'ol's construction in \cite[p.~28]{Kro26}, we choose the complementary polynomial $\mathsf Q_k$ on each block to include the leading bit in its signs.

We define $K(n)=2^{-k}h(n)$ for $2^k\le n<2^{k+1}$, $k\ge0$, and $K(n)=0$ for $n\le0$. We write $K_N=K\ind_{[1,N)}$, $p_N(\theta)=\sum_nK_N(n)e(-n\theta)$ and $\T=\R/\Z$. For dyadic $N,S\ge1$ we have
\begin{equation}\label{tail}
 \|p_N\|_{C^{1/2}(\T)}\lesssim1,\qquad
 \|(K\ind_{[S,\infty)})*F\|_{\ell^2}\lesssim S^{-1/2}\|F\|_{\ell^2}.
\end{equation}
Indeed, by the recursion for $\mathsf P_k$ and $\mathsf Q_k$ in \eqref{rsrec}, we have $|\mathsf P_k|^2+|\mathsf Q_k|^2=2^{k+1}$ on the unit circle. The $k$th block $2^{-k}e(-2^k\theta)\mathsf Q_k(e(-\theta))$ has supremum norm $O(2^{-k/2})$ and derivative norm $O(2^{k/2})$ by Bernstein's inequality. Summing $\min(2^{-k/2},2^{k/2}|u|)$ over $k$ yields the bound on the increment of $p_N$. The bound for the tail follows from Plancherel and $\sum_{2^k\ge S}2^{-k/2}\lesssim S^{-1/2}$.

For the lower bound we take $J=2^d$ with $d$ a large integer and $N=J2^J$. On each grid of spacing $s_j=2^j$, $d\le j<d+J$, we set $F_j(bs_j)=s_j h(b)$ for $0\le b<N/s_j$, with $F_j=0$ elsewhere. We write $F=\sum_j F_j$ and $\mathcal A=K_N*F$. Then $\|F\|_{\ell^1}\le NJ$.

\begin{proposition}\label{discP}
The convolution $\mathcal A$ satisfies
\begin{equation}\label{lev}
 |\mathcal A(x)|\gtrsim J\log J
 \quad\text{for at least }N/2\text{ integers }x\in[0,N).
\end{equation}
\end{proposition}

\begin{proof}
For $x\in[0,N)\cap\Z$ write $x=bs_j+z_j$ with $0\le z_j<s_j$. Among the shifts $1\le n<s_j/2$ only $z_j$ can contribute. By the sign identity \eqref{bit} for $h$ we have
\begin{equation}\label{e2}
 h(x)\big((K\ind_{[1,s_j/2)})*F_j\big)(x)
 \ge X_j(x)\cx\sum_{k=j-d}^{j-2}2^{j-k}\ind_{\{2^k\le z_j<2^{k+1}\}} .
\end{equation}
Under uniform counting probability on $[0,N)\cap\Z$, the events in \eqref{e2} are disjoint for fixed $j$, with probabilities $2^{k-j}$. Thus $\E X_j=d-1$ and $\E X_j^2=\sum_{k=j-d}^{j-2}2^{j-k}\le2J$. Each $X_j$ depends only on bits $j-d,\ldots,j-1$, so pairs with $|j-j'|\ge d$ are independent. Applying Cauchy--Schwarz to the other $O(Jd)$ pairs, we obtain
\[
 \operatorname{Var}\Big(\sum_j X_j\Big)\lesssim J^2d,\qquad
 \Prob\Big(\sum_j X_j<J(d-1)/2\Big)\lesssim 1/d .
\]
By the tail estimate \eqref{tail} the remaining translates satisfy
\[
 \Big\|\sum_j(K\ind_{[s_j/2,\infty)})*F_j\Big\|_{\ell^2}
 \lesssim\sum_j s_j^{-1/2}(Ns_j)^{1/2}=J\sqrt N .
\]
At threshold $J(d-1)/4$, Chebyshev's inequality excludes only $O(N/d^2)$ further integers. Since $\mathcal A=K*F$ on $[0,N)\cap\Z$ and $d\sim\log J$, this proves \eqref{lev}.
\end{proof}

\subsection{Transfer to dyadic frequency bands}

We now use the discrete estimate \eqref{lev} to construct a multiplier on several dyadic bands. Let $\mathcal G\subset[0,N)\cap\Z$ be the set in Proposition~\ref{discP} on which the lower bound holds. Since $\|K_N\|_\infty\le1$, we have
\begin{equation}\label{conv}
 \|\mathcal A\|_\infty\le NJ,\qquad |\mathcal A(k)|\gtrsim J\log J\quad(k\in\mathcal G),\qquad
 \#\mathcal G\ge N/2 .
\end{equation}
To distribute each coefficient $\mathcal A(k)$ over an interval, we choose a nonzero nonnegative $\chi\in C_c^\infty((1,2))$ and write $\phi=\check\chi$. Let $R$ be a large power of two independent of $J$ and put $D=D_J=RN$. For integers $J\le t\le2J$ we define
\begin{equation}\label{bands}
 b_{J,t}(2^t\zeta)=\chi(\zeta)p_N(R2^t\zeta) S_t(\zeta),\qquad
 S_t(\zeta)=2^{-t}\sum_{q=0}^{2^t-1}h(q)e(-Rq\zeta).
\end{equation}
Since $S_t(\zeta)=2^{-t}\mathsf P_t(e(-R\zeta))$, by the recursion \eqref{rsrec} for $\mathsf P_t$ and $\mathsf Q_t$ we obtain $\|S_t\|_\infty\lesssim2^{-t/2}$ and, by Bernstein's inequality, $\|S_t'\|_\infty\lesssim R2^{t/2}$. Hence $[S_t]_{C^{1/2}}\lesssim\sqrt R$. The supremum norm of $S_t$ compensates for the bound $[p_N(R2^t\cdot)]_{C^{1/2}}\lesssim (R2^t)^{1/2}$ from \eqref{tail}, so
\begin{equation}\label{reg}
 \sup_{J,t}\|b_{J,t}(2^t\cdot)\|_{C^{1/2}(\R)}\lesssim_R1 .
\end{equation}

For $f\in L^2$ with $\widehat f(\xi)=\sum_b F(b)e(-Rb\xi)$ on $\supp b_{J,t}$, multiplication by $p_N(R\xi)$ replaces the coefficients by $\mathcal A(k)$. Inverting the factors in \eqref{bands} cancels $2^{-t}$ against the dilation factor $2^t$. Thus
\begin{equation}\label{inv}
 T_{b_{J,t}}f(x)=Y_t(x)\cx
 \sum_k \mathcal A(k)\sum_{q=0}^{2^t-1}h(q)\phi\big(2^t(x-Rk)-Rq\big).
\end{equation}
We may choose $c_0,c_1>0$ with $|\phi(y)|\ge 2c_1$ for $|y|\le c_0$, possible since $\phi(0)>0$. For $k\in\mathcal G$ write $x=R(k+z)$ and let
\[
 E_t=\{z\in(1/4,3/4):\dist(2^t z,\Z)<c_0/R\}.
\]
For $z\in E_t$ the term indexed by the nearest integer to $2^t z$ in the inner sum of \eqref{inv} has modulus at least $2c_1$. The other terms there have total modulus at most $\sum_{\ell\ne0}\sup_{|y|\le c_0}|\phi(y+R\ell)|\le c_1$ once $R>4c_0$ is sufficiently large. For $k'\ne k$ we have $|2^t(k-k'+z)-q|\ge2^{t-2}|k-k'|$. By \eqref{conv} and cubic decay of $\phi$, the contribution from all other cells is at most
\[
 C_R NJ\, 2^t \sum_{k'\ne k}(2^t|k-k'|)^{-3}\lesssim_R NJ2^{-2t}=o(1)
\]
since $N=J2^J$ and $t\ge J$. Using the bound for $\mathcal A(k)$ in \eqref{conv} and counting full periods, we deduce
\begin{equation}\label{cell}
 |Y_t(R(k+z))|\gtrsim_R J\log J\quad(k\in\mathcal G,\ z\in E_t),\qquad |E_t|=c_0/R .
\end{equation}

The function $\sum_{t=J}^{2J}\ind_{E_t}$ has integral $(J+1)c_0/R$ and is bounded by $J+1$. It is therefore $\gtrsim_R J$ on a set of measure $\gtrsim_R1$. By \eqref{cell}, $V(x)=\sum_t|Y_t(x)|^2\gtrsim_R J^3\log^2 J$ on a subset of $[0,D]$ of measure $\gtrsim_R D$. For independent symmetric signs let $Z=\sum_t\eps_tY_t$. Expanding the moments, we have $\E|Z|^2=V$ and $\E|Z|^4\le3V^2$. The Cauchy--Schwarz bound $V/2\le(\E|Z|^4)^{1/2}\Prob(|Z|^2>V/2)^{1/2}$ then implies that this probability is at least $1/12$ wherever $V>0$. By integration in $x$ we obtain signs $\eps_{J,t}$ with
\begin{equation}\label{comb}
 \left|\left\{x\in[0,D]:\left|\sum_{t=J}^{2J}\eps_{J,t}Y_t(x)\right|
 \ge c_R J^{3/2}\log J\right\}\right|\gtrsim_R D .
\end{equation}

\subsection{Compactly supported tests and sharpness}
To prove sharpness with a single symbol, we rescale $[0,D_J]$ to $Q_0$ and use the signs $\eps_{J,t}$ obtained in \eqref{comb}. We define
\begin{equation}\label{Mdef}
 M(\xi)=\sum_{J=2^d,\ d\ge d_0}\ \sum_{t=J}^{2J}
 \eps_{J,t}\, b_{J,t}(\xi/D_J).
\end{equation}
For $d_0$ sufficiently large the intervals $\mathcal I_J=D_J[2^{J-2},2^{2J+3}]$ are disjoint since $D_{2J}/D_J=2^{J+1}$. Each summand of $M$ in \eqref{Mdef} is smooth and supported in $D_J2^t(1,2)$, a dyadic band because $D_J$ is a power of two. The sum is locally finite, so $M\in C^\infty(\R)$ and $B(M)\lesssim_R1$ by \eqref{reg}. For each $\eta\in C_c^\infty(\R\setminus\{0\})$, only boundedly many bands at comparable scales meet its support after rescaling. Hence $\sup_j\|\eta M(2^j\cdot)\|_{C^{1/2}(\R)}\lesssim_{\eta,R}1$.

We choose Schwartz functions $w,\psi$ with $\widehat w\in C_c^\infty((1,2))$ equal to one on $\supp\chi$ and $\widehat\psi\in C_c^\infty((-2,2))$ equal to one on $[-1,1]$. With $(\mathsf D_\ell v)(x)=2^\ell v(2^\ell x)$, we introduce
\begin{equation}\label{tests}
 H_J(x)=\sum_b F(b)(\mathsf D_J w)(Dx-Rb),\qquad
 O_J(x)=\sum_b F(b)(\mathsf D_{2J+2}\psi-\mathsf D_{J-2}\psi)(Dx-Rb).
\end{equation}
The Fourier support of $H_J$ lies in $D2^J(1,2)$. The difference $\widehat\psi(2^{-2J-2}\xi)-\widehat\psi(2^{-J+2}\xi)$ equals one on $[2^J,2^{2J+1}]$ and vanishes for $|\xi|\notin[2^{J-2},2^{2J+3}]$. Hence only the summands of $M$ in \eqref{Mdef} indexed by this $J$ contribute to $T_M O_J$. Since $T_{b(\cdot/D)}[f(D\cdot)](x)=(T_b f)(Dx)$, the formula for $Y_t$ in \eqref{inv} gives
\begin{equation}\label{vals}
 T_M H_J(x)=\eps_{J,J}Y_J(Dx),\qquad
 T_M O_J(x)=\sum_{t=J}^{2J}\eps_{J,t}Y_t(Dx).
\end{equation}
Since $\HH H_J=-iH_J$ and $\|F\|_{\ell^1}\le NJ$, the tests in \eqref{tests} satisfy
\begin{equation}\label{size}
 \|H_J\|_{H^1}+\|O_J\|_1\lesssim D^{-1}NJ\lesssim J,\qquad
 \|O_J\|_\infty\le A_J\cx C JN2^{2J}.
\end{equation}

We now localize the functions $H_J$ and $O_J$ in \eqref{tests}. Choose $0\le\theta\le1$ in $C_c^\infty(Q^\circ)$ equal to one on $[-1/2,3/2]$ and $\omega\in C_c^\infty(Q^\circ)$ with $\int\omega=1$. Put
\[
 \widetilde H_J=\theta H_J-\omega\int\theta H_J,\qquad
 \widetilde O_J=\theta O_J.
\]
Every center $Rb/D$ in \eqref{tests} lies in $[0,1]$, so on $\supp(1-\theta)$ we have $|Dx-Rb|\gtrsim D(1+|x|)$. By rapid decay, for $U=H_J,O_J$ we have
\[
 |(1-\theta)U(x)|\lesssim JN D^{-3}2^{-2(J-2)}(1+|x|)^{-3}.
\]
Since $\int H_J=0$, the correction coefficient tends to zero. For a Schwartz function $u$ of integral zero, $x\HH u=\HH(xu)$ because $\widehat u(0)=0$. By Cauchy--Schwarz and Plancherel, $\|u\|_{H^1}\lesssim\|(1+|x|)u\|_2$. The Hardy norm of $\widetilde H_J-H_J$ is therefore $o(1)$. Both output errors are $o(1)$ in $L^2$ by Plancherel. Applying \eqref{cell} and \eqref{comb} to the two identities in \eqref{vals} and excluding sets of measure $o(1)$, we find
\begin{equation}\label{e3}
 |T_M\widetilde H_J|\gtrsim_R J\log J,\qquad
 |T_M\widetilde O_J|\gtrsim_R J^{3/2}\log J
\end{equation}
on respective subsets of $Q_0$ of measure $\gtrsim_R1$. The first bound in \eqref{e3} and \eqref{size} yield $\|T_M\widetilde H_J\|_{L^{1,\infty}(Q_0)}\gtrsim_R (\log J)\|\widetilde H_J\|_{H^1}$, proving \eqref{h1}.

If the local estimate \eqref{loc} holds for $M$, then \eqref{e3} and \eqref{size} imply
\[
 J^{3/2}\log J\lesssim_{R,\Psi}\|\widetilde O_J\|_{L^\Psi(Q)}
 \le 1+C J\frac{\Psi(A_J)}{A_J},
\]
by convexity and the bound $\int_Q\Psi(|\widetilde O_J|/a)\le a^{-1}\|\widetilde O_J\|_1\Psi(A_J)/A_J$ for $a\ge1$. For any sufficiently large $t$, there is a dyadic $J$ with $A_J\le t<A_{2J}$. By monotonicity of $\Psi(t)/t$ and $\log A_{2J}\sim J$, we infer
\[
 \frac{\Psi(t)}{t}\ge\frac{\Psi(A_J)}{A_J}
 \gtrsim_{R,\Psi} \sqrt J\log J\gtrsim\frac{\Phi(t)}t .
\]
When $p$ is close to one, we choose a dyadic $J\in[P,2P)$. By \eqref{size}, $\|\widetilde O_J\|_p\le(CJ)^{1/p} A_J^{1-1/p}\lesssim J$ since $(p-1)\log A_J\lesssim1$. Thus the bound for $T_M\widetilde O_J$ in \eqref{e3} yields $N_p(M)\gtrsim_R\sqrt P\log(\e+P)$. Together with Section~\ref{up} this proves \eqref{popt} after dividing $M$ by a constant independent of $J$ to ensure $B(M)\le1$. This completes the proof of Theorem~\ref{hold}.

\Needspace{8\baselineskip}
\begin{remark}\label{kra}
The construction on the band $t=J$ also answers the question on disjoint intervals posed by Krause in \cite[Problem~1.6]{Kra14}. For $a_J(\xi)=b_{J,J}(2^J\xi)$ and $f_J(x)=H_J(x/(D2^J))$, we obtain from \eqref{reg} that $\|a_J\|_\infty+v_2(a_J;\R)\lesssim_R1$ since $a_J$ vanishes outside $(1,2)$. By dilation in the formula for $Y_J$ in \eqref{inv}, $T_{a_J} f_J(x)=Y_J(2^{-J}x)$. Hence \eqref{cell} and \eqref{size} imply $\|T_{a_J}f_J\|_{L^{1,\infty}(\R)}\gtrsim_R(\log J)\|f_J\|_1$. No uniform weak $(1,1)$ estimate holds even for one interval. The same counterexample applies to any finite number of disjoint intervals by assigning zero symbols to the remaining intervals.
\end{remark}

\noindent\textbf{Acknowledgements.}
\noindent S.-C. Mao is supported by the China Postdoctoral Science
Foundation (Grant No.~2026M793367).  Y.~Zhang is supported by the European Research Council under the European Union's Horizon 2020 research and innovation programme (grant agreement No.~945655, GEOSUB).

\bigskip
\noindent\textbf{AI declaration.}
The authors used AI tools to assist with the preliminary investigation and the manuscript revision, who are responsible for the mathematical contents.

\Needspace{7\baselineskip}
\pdfbookmark[1]{References}{refs}

\Needspace{7\baselineskip}
\medskip\noindent
\textbf{Sheng-Chen Mao} (corresponding author)\\
School of Mathematics and Statistics, Lanzhou University\\
No. 222 Tianshui South Road, Lanzhou 730000, P.R. China\\
\texttt{maoshengchen@lzu.edu.cn}\quad\texttt{maosci@163.com}

\medskip\noindent
\textbf{Ye Zhang}\\
SISSA, via Bonomea 265, 34136 Trieste, Italy\\
\texttt{yezhang@sissa.it}\quad\texttt{zhangye0217@gmail.com}

\begin{thebibliography}{99}

\bibitem{BCPV25}
O.~Bakas, V.~Ciccone, I.~Parissis and M.~Vitturi,
\emph{Endpoint estimates for higher order Marcinkiewicz multipliers},
Rev. Mat. Iberoam. \textbf{41} (2025), no.~4, 1271--1304,
\doi{10.4171/RMI/1518}.

\bibitem{CRS88}
R.~Coifman, J.~L. Rubio de Francia and S.~Semmes,
\emph{Multiplicateurs de Fourier de $L^p(\mathbb R)$ et estimations quadratiques},
C. R. Acad. Sci. Paris S\'er. I Math. \textbf{306} (1988), no.~8, 351--354.

\bibitem{Gra14}
L.~Grafakos,
\emph{Classical Fourier Analysis}, 3rd ed.,
Graduate Texts in Mathematics \textbf{249}, Springer, New York, 2014,
\doi{10.1007/978-1-4939-1194-3}.

\bibitem{Kra14}
B.~Krause,
\emph{Some optimizations for (maximal) multipliers in $L^p$},
preprint (2014), \arxiv{1402.1804}.

\bibitem{Kro26}
S.~Kr\'ol,
\emph{Marcinkiewicz-type multiplier theorems and Littlewood--Paley inequalities for partitions with prescribed interval lengths},
preprint (2026), \arxiv{2612.16886v1}.

\bibitem{Rud59}
W.~Rudin,
\emph{Some theorems on Fourier coefficients},
Proc. Amer. Math. Soc. \textbf{10} (1959), no.~6, 855--859,
\doi{10.2307/2033608}.

\bibitem{Ste93}
E.~M. Stein,
\emph{Harmonic Analysis: Real-Variable Methods, Orthogonality, and Oscillatory Integrals},
Princeton Mathematical Series \textbf{43}, Princeton University Press, Princeton, NJ, 1993.

\bibitem{TW01}
T.~Tao and J.~Wright,
\emph{Endpoint multiplier theorems of Marcinkiewicz type},
Rev. Mat. Iberoam. \textbf{17} (2001), no.~3, 521--558,
\doi{10.4171/RMI/303}.

\end{thebibliography}
\end{document}